\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\SetSymbolFont{letters}{normal}{OML}{cmm}{m}{it}
\SetSymbolFont{letters}{bold}{OML}{cmm}{b}{it}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Thin Lattice Four-Polytopes of Width One and Joins of a Parallelogram with a Segment},
  pdfauthor={Taejun Kim},
  pdfsubject={Local h-star polynomials of four-dimensional lattice polytopes},
  pdfkeywords={lattice width, local h-star polynomial, thin polytope, lattice join, Ehrhart theory}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\RR}{\mathbf{R}}
\newcommand{\ZZ}{\mathbf{Z}}
\newcommand{\QQ}{\mathbf{Q}}
\newcommand{\ellh}{\ell^*}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\codeg}{\operatorname{codeg}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\cay}{\operatorname{Cay}}

\title{Thin Lattice Four-Polytopes of Width One\\
and Joins of a Parallelogram with a Segment}
\author{Taejun Kim}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
A lattice polytope is thin if its local $h^*$-polynomial vanishes.
For lattice four-polytopes of width one, we compute this polynomial
from interior lattice point counts in the two layers and their Minkowski
sum. All interiors are taken in the common ambient three-dimensional
space. Without assuming that the polytope is spanning, we prove that
it is thin exactly when one layer is a point or the sum has no interior
lattice point. Every thin four-polytope of width one is a lattice pyramid or has
Ehrhart degree at most two. Among geometric joins of a parallelogram
and a segment, exactly two thin lattice four-polytopes have width at
least two, up to lattice equivalence. Both have width two and vertex
lattice of index eight.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.} 52B20.\par}
\smallskip
\noindent{\small\textit{Keywords.} Local $h^*$-polynomial, thin polytope,
lattice width, lattice join, Ehrhart theory.\par}

\section{Introduction}
When does the local $h^*$-polynomial of a lattice four-polytope $P$
of width one vanish? Write $A$ and $B$ for its two layers, translated
into a common three-dimensional lattice. Then $P$ is \emph{thin},
that is, $\ellh_P(t)=0$, if and only if one layer is a point or
$A+B$ contains no interior lattice point. All interiors are taken in
the ambient three-dimensional space, even when neither layer is a
facet. No spanning hypothesis is needed. A point layer gives a lattice
pyramid. If both layers have positive dimension, thinness is equivalent
to $\deg P\le2$, where $\deg P$ is the degree of the Ehrhart numerator
$h_P^*(t)$.

A lattice $d$-polytope is \emph{trivially thin} if $2\deg P\le d$ and
\emph{spanning} if its lattice points affinely generate the ambient
lattice. Borger, Kretschmer and Nill~\cite[Question~3.16(2)]{BKN24}
asked whether every spanning thin polytope is trivially thin or a free
join. In a free join the homogenized lattices of the two factors split
as a direct sum. The answer is affirmative through dimension three.
Kurylenko and Nill~\cite[Question~5.3 and Corollary~5.4]{KuN26} restated
the question and gave counterexamples in every dimension at least five.
Kurylenko's classification settles the case of four-dimensional
simplices~\cite{Kur26}.

\paragraph{Two layers.}
Borger, Kretschmer and Nill~\cite[Proposition~4.5 and proof of
Theorem~4.3, case~(2)]{BKN24} used the ambient interiors of the layers
and the middle slice of $2P$ in dimension three. In dimension four,
let $i(K)$ count the lattice points in the ambient three-dimensional
interior of $K$. Thus $i(K)=0$ if $\dim K<3$.
Theorem~\ref{thm:width} gives
\[
  \ellh_P(t)=\bigl(i(A+B)-i(A)-i(B)\bigr)(t^2+t^3).
\]
When both layers are full-dimensional, the difference of counts is
the geometric genus in Khovanski\u{\i}'s
formula~\cite[Theorem~22 and Remark~23]{Nil20}. For lower-dimensional
layers, using relative interiors can make the difference
negative~\cite[Example~24]{Nil20}. If either layer contains an ambient
interior lattice point, a sumset estimate gives a lower bound for the
coefficient that is strictly positive when the other layer is not a point.

\paragraph{Changing the lattice.}
For width at least two, we restrict the classification to geometric
joins of a parallelogram and a segment. The affine function equal to
zero on one factor and one on the other may take fractional values on
the ambient lattice. Theorem~\ref{thm:joins} allows every lattice
containing the vertices, without assuming that the quotient by the
vertex lattice is cyclic or that the factor lattices remain unchanged.

The data accompanying~\cite{BKN24} list thin four-polytopes by volume.
Our proof starts with arbitrary vertex lattice index. Counting lattice
points separately in each coset forces the index to be eight and leaves
exactly two thin joins of width at least two up to lattice equivalence.
Both have width two. One is spanning of degree two. The other has
degree three and its lattice points affinely generate a sublattice of
index two. The finite computations in the supplement check examples
and bounded ranges of indices independently of the proof.

The spanning question therefore has an affirmative answer for both
classes. The general four-dimensional case remains open.

\section{A facet count in dimension four}\label{sec:facets}
Let $M$ be a lattice of rank $d$ and let $P$ be a full-dimensional
lattice polytope in $M_\RR=M\otimes_\ZZ\RR$. Write $I(Q)$ for the number
of lattice points in the relative interior of a nonempty polytope $Q$.
Use the induced affine lattice $M\cap\aff(F)$ on each nonempty face
$F$ of $P$. The Ehrhart series and its reciprocal are
\begin{equation}\label{eq:reciprocity}
 \sum_{m\ge0}|mP\cap M|t^m=\frac{h_P^*(t)}{(1-t)^{d+1}},
 \qquad
 \sum_{m\ge1}I(mP)t^m=\frac{t^{d+1}h_P^*(t^{-1})}{(1-t)^{d+1}}.
\end{equation}
In particular $\codeg P=d+1-\deg P$ is the first positive $m$ with
$I(mP)>0$. We call $P$ \emph{hollow} if $I(P)=0$.

With the convention of~\cite[Definition~2.13]{BKN24}, the local
$h^*$-polynomial is
\begin{equation}\label{eq:local}
  \ellh_P(t)=\sum_{\emptyset\le F\le P}
      (-1)^{d-\dim F} h_F^*(t)\,g([F,P]^*;t).
\end{equation}
Here $h_\emptyset^*=1$, $\dim\emptyset=-1$, and $g$ is Stanley's
toric $g$-polynomial of the dual interval. It equals one for a
Boolean interval and has degree at most $\lfloor(\rho-1)/2\rfloor$
for rank $\rho\ge1$. We use the symmetry
$\ellh_P(t)=t^{d+1}\ellh_P(t^{-1})$ and the bound
$\deg\ellh_P\le\deg P$ from~\cite[Theorem~2.16]{BKN24}.
These imply vanishing when $2\deg P\le d$.

\begin{lemma}\label{lem:facets}
For a lattice four-polytope $P$ put $S(P)=\sum_{F\ {\rm facet}} I(F)$.
Then
\begin{equation}\label{eq:facets}
 \ellh_P(t)= I(P)(t+t^4)
       +\bigl(I(2P)-5I(P)-S(P)\bigr)(t^2+t^3).
\end{equation}
In particular, thinness is equivalent to hollowness and $I(2P)=S(P)$.
\end{lemma}
\begin{proof}
In~\eqref{eq:local} the upper interval of a proper face of dimension $j$
has rank $4-j$. For $j=-1,0,1,2$ the respective degree bounds for the
summands are $2,1,2,2$. Thus only $P$ contributes to $[t^4]$, and only
$P$ and its facets contribute to $[t^3]$. By~\eqref{eq:reciprocity},
$h_4^*(P)=I(P)$ and $h_3^*(P)=I(2P)-5I(P)$, where $h_j^*=[t^j]h^*$.
Each facet contributes $-h_3^*(F)=-I(F)$. Symmetry gives the two
remaining coefficients and forces the constant term to vanish.
\end{proof}

\section{Width one}\label{sec:width}
The lattice width of $P$ is the least range on $P$ of a nonzero
integral linear functional on $M$. Suppose $d=4$ and choose a functional
$\lambda$ of range one. It is primitive. Translate a lower vertex to
zero, so that $\lambda(P)=[0,1]$, and choose an upper vertex $v$.
Then $N=\ker\lambda$ has rank three and $M=N\oplus\ZZ v$.
Writing $x+kv$ as $(x,k)$ gives the two-layer Cayley presentation
\begin{equation}\label{eq:layers}
 P=\cay(A,B):=\conv\bigl((A\times\{0\})\cup(B\times\{1\})\bigr),
 \qquad A,B\subset N_\RR .
\end{equation}
All vertices have integral height, so $A,B$ are lattice polytopes.
The sum of their direction spaces has dimension three since $P$ has
dimension four. Thus $A+B$ has dimension three. We always count in
$N$ itself, even if the layer differences generate a proper sublattice.
In particular $i(K)=|\operatorname{int}_{N_\RR}(K)\cap N|$ is zero
when $\dim K<3$.

\begin{theorem}\label{thm:width}
For any presentation~\eqref{eq:layers} of a lattice four-polytope,
\begin{equation}\label{eq:width}
 \ellh_P(t)=c(A,B)(t^2+t^3),\qquad
 c(A,B)=i(A+B)-i(A)-i(B).
\end{equation}
If $i(A)>0$, then $c(A,B)\ge |B\cap N|-i(B)-1$, and symmetrically
for $i(B)>0$. The polytope $P$ is thin if and only if a layer
is a point or $i(A+B)=0$. A point layer gives a lattice pyramid.
If both layers have positive dimension, thinness is equivalent to
$\deg P\le2$.
\end{theorem}

\begin{proof}
\emph{The two counts.}
The open interval between the two layer heights contains no integer.
Hence $P$ is hollow and any facet meeting both heights has no
relative-interior lattice point. A facet of constant height is an
entire three-dimensional layer. Thus $S(P)=i(A)+i(B)$.

An interior lattice point of $2P$ must have height one. Its slice is
$(A+B)\times\{1\}$, since the two coefficients in a convex combination
of the layers at heights zero and two must be equal. The interior of
the slice in its hyperplane is exactly the section of
$\operatorname{int}(2P)$. Indeed, a supporting functional of $2P$ at an
interior point of the slice would be constant on the slice. It would
be a multiple of $\lambda$, which cannot attain an extremum there.
The reverse inclusion follows by intersecting an open ball with the
hyperplane. Consequently $I(2P)=i(A+B)$, and
Lemma~\ref{lem:facets} gives~\eqref{eq:width}.

\emph{The bound and its consequence.}
Suppose $i(A)>0$. In a lexicographic order on $N$, list the interior
lattice points of $A$ as $a_1<\cdots<a_r$ and the lattice points of
$B$ as $b_1<\cdots<b_s$. Translation preserves the order, so
\[
 a_1+b_1<\cdots<a_r+b_1<a_r+b_2<\cdots<a_r+b_s
\]
is a chain of $r+s-1$ interior lattice points of $A+B$, with the last
part omitted if $s=1$. This gives the stated bound. If $\dim B>0$,
at least two vertices of $B$ lie outside its ambient interior, so the
bound is positive. Hence thinness with two positive-dimensional layers
forces $i(A)=i(B)=0$, and then $i(A+B)=0$.

Conversely, $i(A+B)=0$ forces both individual counts to vanish by
translation by any lattice point of the other layer. Also,
$I(2P)=0$ is equivalent here to $\codeg P\ge3$, or $\deg P\le2$.
Finally, if one layer is a point, the other is a facet and the
apex is at primitive lattice distance one. This is a lattice pyramid,
and the sum is a lattice translate of the other layer.
\end{proof}

\begin{example}\label{ex:lower}
For an integer $L\ge1$ let $A=[0,L]\times\{(0,0)\}$ and
$B=\{0\}\times3\Delta_2$ in $\ZZ^3$, where
$\Delta_j=\conv(0,\mathbf e_1,\ldots,\mathbf e_j)$.
The two layers have no ambient interior. Their sum has the interior
lattice points $(s,1,1)$ for $1\le s<L$. Thus
$\ellh_P=(L-1)(t^2+t^3)$. Using relative interiors for the two layers
would give the incorrect coefficient $(L-1)-(L-1)-1=-1$.
\end{example}

\begin{remark}
When $A$ is three-dimensional and $B$ contains a lattice segment
$T$ of positive length, the qualitative implication
$i(A)>0\Rightarrow\ellh_P\ne0$ also follows from
\cite[Theorem~3.1(1), (3.2)]{KuN26}. Translate an endpoint of $T$ to
zero by an integral shear. With $u$ primitive along $T$ and $\pi$
the quotient by $\ZZ u$, specialization at $(t,1)$ gives
$\ellh_{\cay(T,A)}=\operatorname{length}_{\ZZ}(T)t\,\ellh_{\pi A}$.
The polygon $\pi A$ has an interior lattice point, so
$\ellh_{\pi A}\ne0$ by~\cite[Theorem~2.16(4)]{BKN24}. Interchanging the
layers and using monotonicity for full-dimensional inclusions
\cite[Corollary~2.22]{BKN24} gives the assertion. The bound above
uses all lattice points of $B$.
\end{remark}

\section{Joining a parallelogram and a segment}\label{sec:joins}
A \emph{geometric join} of two nonempty faces $F,G$ is
$P=\conv(F\cup G)$ with $\dim P=\dim F+\dim G+1$.
For a parallelogram and a segment this condition gives affine
coordinates $(x_1,x_2,y,k)$ in which the factors are
\[
 F=[0,1]^2\times\{(0,1)\},\qquad
 G=\{(0,0)\}\times[0,1]\times\{0\}.
\]
Indeed, take one endpoint of $G$ as origin. The two edge vectors at
a corner of $F$, the edge vector of $G$ and the vector to that corner
are linearly independent. They generate the vertex-difference lattice
$V=\ZZ^4$ in these coordinates. Thus all lattice realizations of this
join are obtained by taking a finite-index overlattice $M\supseteq V$.
Write
\[
 \Gamma=M/V\subset(\QQ/\ZZ)^4,\qquad
 \nu=[M:V],\qquad s=[M:\langle P\cap M\rangle_\ZZ].
\]
Since $0$ is a vertex, $s=1$ means that $P$ is spanning. It is possible
to have $s=1$ and $\nu>1$.

In $DP$ for positive integral $D$, the factor heights $k$ and $D-k$
sum to the homogenizing height $D$. The six facet inequalities are
\begin{equation}\label{eq:six}
 0\le x_1\le k,\qquad 0\le x_2\le k,\qquad 0\le y\le D-k .
\end{equation}
The coordinate $k$ witnesses width one exactly when $k(M)\subseteq\ZZ$.
A fractional value rules out this particular witness. Other directions
must still be tested.

\begin{theorem}\label{thm:joins}
Let $P$ be the geometric join above, with any lattice $M\supseteq V$.
Up to affine lattice equivalence, the thin realizations of width at
least two are precisely the following two. For $r\in\{0,\tfrac14\}$, put
\[
 h_1=(\tfrac12,0,\tfrac12,0),\quad
 h_2=(0,\tfrac12,\tfrac12,0),\quad
 w_r=(r,r,0,\tfrac12),\quad
 M_r=V+\ZZ h_1+\ZZ h_2+\ZZ w_r.
\]
Their invariants are
\begin{center}
\normalfont
\begin{tabular}{@{}ccccc@{}}
\toprule
 Lattice & Width & $\nu$ & $s$ & $h_P^*(t)$ \\
\midrule
 $M_0$ & $2$ & $8$ & $1$ & $1+6t+9t^2$\\
 $M_{1/4}$ & $2$ & $8$ & $2$ & $1+3t+11t^2+t^3$\\
\bottomrule
\end{tabular}
\end{center}
In particular a spanning thin join of this shape is a lattice
pyramid or has degree at most two.
\end{theorem}

\subsection{Counting by cosets}
Use $x_1,x_2,y,k$ also for the coordinate homomorphisms
$\Gamma\to\QQ/\ZZ$. All equalities of residues below are modulo one.
We first give necessary and sufficient conditions for thinness without
imposing a width condition.

\begin{lemma}\label{lem:cosets}
The join is thin if and only if every $\gamma\in\Gamma$ satisfies
both implications
\begin{align}
 k=0 &\ \Longrightarrow\ x_1=0\ \text{or}\ x_2=0\ \text{or}\ y=0,
       \label{eq:integral}\\
 k\ne0 &\ \Longrightarrow\ y=0\ \text{or}\ k+y=0 .
       \label{eq:fractional}
\end{align}
\end{lemma}
\begin{proof}
First suppose $P$ is hollow. For each coset subtract its contribution
to $S(P)$ from its contribution to $I(2P)$, and denote the result by
$d_\gamma$. We shall see that every $d_\gamma$ is nonnegative.

If $k=0$ modulo one, a point of $P$ in the coset lies in $F$ or $G$.
Neither can meet the relative interior of a facet. An interior point
of $2P$ must have actual height $k=1$ and $x_1,x_2,y\in(0,1)$.
There is exactly one such point if all three residues are nonzero,
and none otherwise. This gives~\eqref{eq:integral} as the criterion
for $d_\gamma=0$ in this case.

Now take the representative $(u_1,u_2,v,a)\in[0,1)^4$ with $0<a<1$.
Define the indicators
\[
\begin{array}{ll}
 e_i=\ind_{\{0<u_i<a\}}, & b_i=\ind_{\{u_i\in\{0,a\}\}}\quad(i=1,2),\\
 f=\ind_{\{0<v<1-a\}}, & b_3=\ind_{\{v\in\{0,1-a\}\}} .
\end{array}
\]
At height $a$ in $P$, the interior count is $e_1e_2f=0$.
A relative-interior point of a facet has exactly one equality
in~\eqref{eq:six}, so the facet count is
$b_1e_2f+b_2e_1f+b_3e_1e_2$. In $2P$ the possible heights are
$a$ and $1+a$. At height $a$ the open $y$-interval has gained one
unit of length. At height $1+a$ both open $x_i$-intervals have
gained one unit. Each increase adds exactly one representative.
The two interior counts are therefore
$e_1e_2(1+f)$ and $(1+e_1)(1+e_2)f$. Subtracting the facet count
and using $e_1e_2f=0$ gives
\begin{equation}\label{eq:surplus}
 d_\gamma=e_1e_2(1-b_3)
       +f\bigl(1+e_1(1-b_2)+e_2(1-b_1)\bigr)\ \ge\ f .
\end{equation}

If $P$ is thin, Lemma~\ref{lem:facets} gives hollowness and
$\sum_\gamma d_\gamma=0$. Thus $f=0$ for both $\gamma$ and $-\gamma$.
The first excludes $0<v<1-a$. The second excludes $1-a<v<1$,
since then $0<1-v<a$. This proves~\eqref{eq:fractional}.
Conversely, under~\eqref{eq:fractional} every fractional-height
coset has $b_3=1$ and $f=0$. Such cosets contribute no interior
point to $P$, and neither do integral-height cosets. Thus $P$ is
hollow. Now~\eqref{eq:integral} and~\eqref{eq:surplus} give
$d_\gamma=0$ everywhere, proving thinness.
\end{proof}

\begin{example}[An integral layer coordinate]\label{ex:cyclic}
Suppose $M=V+\ZZ(\xi_1,\xi_2,\eta,0)/\nu$ with integer numerators
and generator of order $\nu$ modulo $V$. Both factor lattices are
unchanged exactly when
$\gcd(\nu,\eta)=\gcd(\nu,\xi_1,\xi_2)=1$. Indeed, a nonzero multiple
modulo $V$ meets $\aff(F)$ precisely when its $y$-coordinate is
integral, and meets $\aff(G)$ precisely when both $x_i$ are integral.
Under these conditions, all lattice points of $P$ are vertices, so
$s=\nu$. Counting the residues in~\eqref{eq:integral} gives
\[
 \ellh_P(t)=
 \bigl(\nu-\gcd(\nu,\xi_1)-\gcd(\nu,\xi_2)+1\bigr)(t^2+t^3).
\]
Indeed among the $\nu$ multiples only zero has $y=0$, and it is the
unique common zero of $x_1,x_2$. For $(\xi_1,\xi_2,\eta)=(1,1,1)$
and $\nu=2$ the coefficient is one. In the vertex lattice alone it
is zero.
\end{example}

\subsection{The two lattice classes}
We use the following special case of Scorza's three-subgroup
theorem~\cite{Sco26}. We include the short proof.
\begin{lemma}\label{lem:cover}
If an abelian group is the union of three proper subgroups with
trivial common intersection, then it is isomorphic to $(\ZZ/2)^2$
and each subgroup has order two.
\end{lemma}
\begin{proof}
A group cannot be the union of two proper subgroups. If neither contains
the other, choose one element in each set difference. Their sum belongs
to neither subgroup.
Thus each of the three subgroups contains an element outside the other
two. If $u$ lies in the first two and $v$ lies only in the third,
then $u+v$ lies in neither of the first two. Thus $u+v$ and hence $u$
belong to the third.
Hence the pairwise intersections are trivial.
For nonzero $u$ in the first subgroup and $v$ in the second, $u+v$
lies in the third. Fixing $v$ and subtracting two such sums shows that
there is at most one nonzero $u$. The same holds for each subgroup,
giving the claim.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{thm:joins}]
\emph{First projection.}
Assume thinness and width at least two. Each of $k,y,k+y$ has real
range $[0,1]$ on $P$, so none is identically zero on $\Gamma$ as a
residue. By~\eqref{eq:fractional} the image of $(k,y)$ is covered by
the kernels of these three characters. Their common intersection in
the image is zero. Lemma~\ref{lem:cover} shows that the image is
$\{0,\tfrac12\}^2$.

\emph{Integral heights.}
Let $H=\ker(k\colon\Gamma\to\QQ/\ZZ)$. The character $y$ is nonzero
on $H$ by the first projection. If $x_i$ vanished on $H$, it would
factor through the order-two image of $k$. Thus either $x_i$ or
$k-x_i$ would be integral on $M$, giving width one.
Now~\eqref{eq:integral} covers $H$ by the three proper kernels of
$x_1,x_2,y$. Their common intersection in $H$ is trivial. Applying
Lemma~\ref{lem:cover} again, each nonzero member of $H$ has one zero
and two halves in its first three coordinates. Hence
\[
 H=\{0,h_1,h_2,h_1+h_2\}\pmod V,\qquad |\Gamma|=2|H|=8.
\]

\emph{Lifting the other height.}
Choose a class $w$ with $k=\tfrac12$. Its double is in $H$ and has
$y=0$, so $2w=0$ or $h_1+h_2$. By adding $h_1,h_2$ as needed,
reduce each $x_i$ independently to $[0,\tfrac12)$. They then both
equal $0$ in the first case and $\tfrac14$ in the second.
If $y=\tfrac12$, interchange the endpoints of $G$ by
$y\mapsto1-k-y$. This affine symmetry preserves $V$, and its linear
part fixes $H$ modulo $V$. It carries the entire lattice to the
lattice with the new lift, whose $y$-residue is zero.
This gives precisely $M_0$ and $M_{1/4}$ as candidates.

\emph{Verification and invariants.}
For each candidate the classes are $H$ and $w_r+H$.
They satisfy~\eqref{eq:integral} and~\eqref{eq:fractional}, hence
both polytopes are thin. The functional $2k$ gives width at most two.
If $a_1x_1+a_2x_2+by+ck$ gave width one, its coefficients would be
integers since $V\subset M_r$. Choose its sign so its range is $[0,1]$,
using the vertex at zero. On the square one has $|a_1|+|a_2|\le1$,
and on the segment $b\in\{0,1\}$. Integrality on $h_1,h_2$ makes
$a_1,a_2,b$ congruent modulo two, forcing all three to vanish.
Then $c=1$ is impossible on $w_r$.

At integral heights $P$ contains the six vertices and the centre of
$F$, of class $h_1+h_2$. At height $\tfrac12$ the section is
$[0,\tfrac12]^3$. For $r=0$ each of the four classes in $w_r+H$
contributes one point, and together they generate $\Gamma$.
For $r=\tfrac14$ only $w_r$ contributes, since adding either half
in an $x_i$-coordinate exceeds $\tfrac12$. The classes represented
in $P$ then generate $\langle w_r\rangle$ of order four,
as $2w_r=h_1+h_2$ modulo $V$. This proves the two values of $s$.

Thus $h_1^*(P)=|P\cap M_r|-5$ is $6$ or $3$, respectively.
Only the point at height $\tfrac12$ for $r=\tfrac14$ lies in the
relative interior of a facet. Therefore $h_3^*(P)=I(2P)=S(P)$ is
$0$ or $1$. Finally
\[
 h_P^*(1)=[M_r:V]\,4!\int_0^1 k^2(1-k)\,dk=16
\]
by normalized volume. This determines $h_2^*$ and distinguishes the
two lattices as realizations of $P$. The spanning assertion follows
from the table and Theorem~\ref{thm:width}.
\end{proof}

\newpage
\section{The remaining four-dimensional case}
For a geometric join $P=\conv(F\cup G)$ set
$L=M\oplus\ZZ$ and $L_J=L\cap\operatorname{span}_\RR(J\times\{1\})$
for $J=F,G$. The join is \emph{free} if $L=L_F\oplus L_G$.
In particular a lattice pyramid is a free join with a point. Indeed,
in coordinates with the base at height zero and the apex at height
one, the integral height splits off the homogenized apex vector.
More generally, if $P$ spans and all its lattice points lie on the two
factors, their homogenizations generate $L$ and lie in $L_F\oplus L_G$.
This is the observation preceding~\cite[Question~3.16]{BKN24}.

\begin{corollary}\label{cor:remaining}
A spanning thin lattice four-polytope that is neither trivially thin
nor a free join must have degree three and width at least two.
It is non-Gorenstein, is not a simplex and cannot be a geometric
join of a parallelogram with a segment.
\end{corollary}
\begin{proof}
Hollowness gives degree at most three, and failure of trivial thinness
gives degree greater than two. Theorem~\ref{thm:width} rules out width
one. Every positive-dimensional thin Gorenstein polytope has width
one by~\cite[Corollary~6.7]{BKN24}. The simplex exclusion follows
from~\cite{Kur26} as recorded after~\cite[Corollary~5.4]{KuN26}.
The last exclusion is Theorem~\ref{thm:joins}.
\end{proof}

The nonspanning realization $M_{1/4}$ shows why the spanning
hypothesis matters here. It has the same Ehrhart numerator and
spanning index as the width-two simplex of~\cite[Example~3.17]{BKN24},
but has six vertices. The restriction to parallelograms in
Theorem~\ref{thm:joins} enters through the two independent intervals
$[0,k]$ in~\eqref{eq:six}. The proof gives no classification for
arbitrary quadrilaterals or for all four-polytopes of width two.

\paragraph{Verification.}
The supplement gives coset formulas for joins and describes exact
checks of the examples and the classification. The proofs above do
not depend on a bound on the lattice index or on enumeration.

\section*{Statements and Declarations}
\noindent\textit{Disclosure of AI use.}
AI helped develop and check the arguments, draft the manuscript, and write and run verification code.
The revision used OpenAI Codex for these tasks, including the
classification in Section~\ref{sec:joins}. Google Gemini also assisted with proof review.

\clearpage
\pdfbookmark[1]{Supplement: Lattice indices and exact computations}{cayley-supplement}
\begingroup
\setcounter{section}{0}
\setcounter{equation}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\theHsection}{cayleysupp.\arabic{section}}
\renewcommand{\theHequation}{cayleysupp.\arabic{section}.\arabic{equation}}
\newcommand{\htfn}{\operatorname{ht}}
\begin{center}
{\large Supplement}\\[6pt]
{\LARGE Lattice indices and exact computations}
\end{center}

\section{Cosets of the factor lattices}
For a full-dimensional geometric join $P=\conv(F\cup G)$ in a lattice $M$,
put $L=M\oplus\ZZ$. Write $\htfn$ for the last coordinate.
For $J=F,G$ let $\sigma_J=\RR_{\ge0}(J\times\{1\})$,
$U_J=\operatorname{span}_\RR\sigma_J$, and $L_J=L\cap U_J$.
Since $L_\RR=U_F\oplus U_G$ and both summands are rational,
\[
 K=L/(L_F\oplus L_G)
\]
is finite. Each class $\gamma$ has a representative $a=a_F+a_G$ in
this real direct sum. The cosets $a_J+L_J$ depend only on $\gamma$.
For $J=F,G$ set
\[
 H_{J,\gamma}(t)=\sum_{x\in\sigma_J\cap(a_J+L_J)}
           t^{\htfn(x)},\qquad
 p_{J,\gamma}(t)=(1-t)^{\dim J+1}H_{J,\gamma}(t).
\]
The factors can have fractional exponents. Each product has integral
exponents because the two classes together give a class in $L$.
Decomposing each cone point uniquely into its two components gives
\begin{equation}\label{eq:split}
 h_P^*(t)=h_F^*(t)h_G^*(t)+
       \sum_{0\ne\gamma\in K}p_{F,\gamma}(t)p_{G,\gamma}(t).
\end{equation}
Indeed the cone series is the sum of the products of the $H$'s and
$\dim P+1=(\dim F+1)+(\dim G+1)$. The zero class gives the first term.

Each $p_{J,\gamma}$ is a finite sum of rational powers with nonnegative
integer coefficients. Triangulate $\sigma_J$ using its height-one
vertex rays. Move each point infinitesimally in one fixed generic
interior direction to choose a unique maximal cone. This partitions
$\sigma_J$ into half-open cones. In each such cone reduce every ray
coefficient to $[0,1)$ or $(0,1]$, using the latter for an open opposite
facet. Subtracting whole rays preserves the coset. The bounded boxes
give the numerators and the ray multiples give the stated denominator.

For a face $Q=\conv(F'\cup G')$ set
$\Delta_Q=h_Q^*-h_{F'}^*h_{G'}^*$ with $h_\emptyset^*=1$.
In the split lattice $L_F\oplus L_G$ the lattice of each face cone
is the direct sum of its intersections with the two factors. Thus its
Ehrhart numerator is $h_{F'}^*h_{G'}^*$. The face poset is unchanged.
Subtracting the two local face sums and using multiplicativity for
free joins~\cite[Proposition~3.14]{SUPBKN24} yields
\begin{equation}\label{sup:eq:local}
 \ellh_P(t)=\ellh_F(t)\ellh_G(t)+
 \sum_{Q\le P}(-1)^{\dim P-\dim Q}\Delta_Q(t)\,g([Q,P]^*;t).
\end{equation}
The sum includes the empty face, whose correction is zero.
The coefficientwise join inequalities are given in~\cite[Lemma~5.18]{SUPBKN24}.

\section{Three indices for the same join}
Consider the join with coordinates $(x_1,x_2,y,k)$ in the main paper,
given in degree $D$ by $0\le x_i\le k$ and $0\le y\le D-k$.
The vertex differences generate $V=\ZZ^4$. Besides the order of $K$,
the paper uses the vertex index $\nu=[M:V]$ and the spanning index
$s=[M:\langle P\cap M\rangle_\ZZ]$. The following cases illustrate
the distinction.
\begin{center}
\begin{tabular}{@{}lrrrl@{}}
\toprule
 Lattice & $\nu$ & $|K|$ & $s$ & $h_P^*(t)$\\
\midrule
 $V$ & 1 & 1 & 1 & $1+t$\\
 $V+\ZZ(\tfrac12,\tfrac12,\tfrac12,0)$ & 2 & 2 & 2 & $1+t+t^2+t^3$\\
 $M_0$ & 8 & 4 & 1 & $1+6t+9t^2$\\
 $M_{1/4}$ & 8 & 4 & 2 & $1+3t+11t^2+t^3$\\
\bottomrule
\end{tabular}
\end{center}
In $V$ the join is free. In the second row the new coset preserves
both factor lattices and misses every proper face cone. Indeed $k,D$
are integers whereas $x_1,x_2,y$ are half-integral in this coset.
At factor heights $k$ and $m=D-k$ its counts are $k^2$ and $m$,
giving the two numerators $t(1+t)$ and $t$. Thus~\eqref{eq:split}
gives the second row and~\eqref{sup:eq:local} gives $\ellh_P=t^2+t^3$.

In each of the last two rows the classes with integral $k$ are generated
by $h_1=(\tfrac12,0,\tfrac12,0)$ and $h_2=(0,\tfrac12,\tfrac12,0)$
modulo $V$. The square factor satisfies $y=0$, $k=D$ in the cone,
so it gains the class $h_1+h_2$. The segment satisfies $x_1=x_2=k=0$
and gains no class. Hence $L_F\oplus L_G$ has index two over
$V\oplus\ZZ$ and $|K|=8/2=4$. The values of $s$ and $h_P^*$ follow
from the point counts in the proof of Theorem~4.1 of the main paper.

\paragraph{A cyclic quotient.}
More generally take $M=V+\ZZ(\xi_1,\xi_2,\eta,\zeta)/\nu$, where
the four numerators are integers and the class has order $\nu$.
The square factor lattice is unchanged precisely if
$\gcd(\nu,\eta,\zeta)=1$, and the segment factor lattice is unchanged
precisely if $\gcd(\nu,\xi_1,\xi_2,\zeta)=1$.
For the square a nonzero multiple $j$ modulo $\nu$ can be shifted into
$U_F$ by an element of $V\oplus\ZZ$ exactly when $j\eta$ and $j\zeta$
are divisible by $\nu$. Such a multiple exists exactly when their
original numerators have a common divisor greater than one with $\nu$.
For the segment use $j\xi_1,j\xi_2,j\zeta$ in the same test.
The additional condition $\nu\mid\zeta$ makes $k$ integral. It is
needed to use the displayed layers as a width-one presentation.

\section{Exact checks}
The two Python programs use integer and rational arithmetic alone.
Run them from the source directory with Python 3.10 or later.
\begin{verbatim}
python3 -B verification/width_one.py
python3 -B verification/joins.py
\end{verbatim}
The first program checks 164 structured cases and 21 further pairs of
layers. For the latter it constructs supporting hyperplanes, intersects
facets to generate the face poset, counts lattice points in dilates of
each face, and computes the toric $g$-polynomials recursively.
It compares the resulting local polynomial with the three independent
interior counts and checks the quantitative bound when applicable.
It also computes the local polynomials in the segment and triangle
example for $1\le L\le5$.

\newpage
\paragraph{Finite lattice enumeration.}
The second program checks the factor tests on $24\,239$ cyclic
generators of orders $2$ through $10$, counting generators separately.
It also enumerates all overlattices of $V$ of indices $1$ through $24$,
including noncyclic quotients. For reproducibility the steps are as follows.

\begin{enumerate}
\item An overlattice is determined by its dual sublattice in $\ZZ^4$.
Use its unique upper triangular row Hermite matrix $A$ with positive
diagonal, product $\nu$, and $0\le A_{ij}<A_{jj}$ for $i<j$. Then
$M=A^{-1}\ZZ^4$. Representatives for $M/V$ are $q/\nu$ with
$0\le q_i<\nu$ and $Aq\equiv0\pmod\nu$. Solve by back substitution.
\item Orient any width-one linear functional to have range $[0,1]$
on the six vertices. This forces its coefficients into $\{-1,0,1\}$
by taking vertex differences along the four coordinate axes.
Exactly eleven forms have the required vertex values. Test whether
any belongs to the row lattice of $A$.
\item For each lattice of width at least two, enumerate the points
of $P$ and $2P$ in each coset. Count zero slacks among the six
inequalities. An interior point has no tight inequality and a point
in the relative interior of a facet has exactly one. Compare the thinness test
of Lemma~2.1 with the residue conditions in Lemma~4.2 of the main paper.
\item For every thin case found, transform the vertices $v$ to $Av$
and recompute $h^*$ and $\ell^*$ in $\ZZ^4$ from all faces. Compare
the coset list with the two lattices of Theorem~4.1 and their images
under interchange of the segment endpoints.
\end{enumerate}
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Index $\nu$ & Lattices & Width $\ge2$ & Thin and width $\ge2$\\
\midrule
$1$--$7$ & $1\,367$ & $109$ & $0$\\
$8$ & $1\,395$ & $273$ & $4$\\
$9$--$24$ & $198\,915$ & $112\,421$ & $0$\\
\midrule
Total & $201\,677$ & $112\,803$ & $4$\\
\bottomrule
\end{tabular}
\end{center}
The counts precede identification by symmetries. The four lattices
give two pairs under endpoint exchange. This finite comparison checks
the proof on a bounded range. The group argument in the paper covers
arbitrary index.

\smallskip
\noindent{\small\textit{Disclosure of AI use.}
AI helped develop and check the arguments, draft the text, and write and run the verification code. OpenAI Codex assisted with the revision and verification code. Google Gemini also assisted with proof review.}

\endgroup

{\small
\begin{thebibliography}{9}
\setlength{\itemsep}{3pt}
\raggedright
\bibitem{BKN24}
C.~Borger, A.~Kretschmer, and B.~Nill,
\emph{Thin polytopes: lattice polytopes with vanishing local $h^*$-polynomial},
Int.\ Math.\ Res.\ Not.\ IMRN \textbf{2024} (2024), no.~7, 5619--5657.
\href{https://arxiv.org/abs/2207.09323v2}{arXiv:2207.09323v2}.
\href{https://github.com/A-Kretschmer/thin-lattice-polytopes}{Accompanying code and data}.

\bibitem{Kur26}
V.~Kurylenko, \emph{Thin simplices via modular arithmetic},
Combinatorial Theory \textbf{6} (2026), no.~2, article~14.
\href{https://doi.org/10.5070/C6.68698}{doi:10.5070/C6.68698}.

\bibitem{KuN26}
V.~Kurylenko and B.~Nill, \emph{Preserving Hodge vectors of lattice polytopes},
\href{https://arxiv.org/abs/2602.20765v2}{arXiv:2602.20765v2} (2026).

\bibitem{Nil20}
B.~Nill,
\emph{The mixed degree of families of lattice polytopes},
Ann.\ Comb.\ \textbf{24} (2020), 203--216.
\href{https://doi.org/10.1007/s00026-019-00490-3}{doi:10.1007/s00026-019-00490-3}.
Theorem~22, Remark~23 and Example~24 correspond to
Theorem~3.10, Remark~3.11 and Example~3.12 in
\href{https://arxiv.org/abs/1708.03250v1}{arXiv:1708.03250v1}.

\bibitem{Sco26}
G.~Scorza,
\emph{I gruppi che possono pensarsi come somme di tre loro sottogruppi},
Boll.\ Un.\ Mat.\ Ital.\ (1) \textbf{5} (1926), no.~5, 216--218.
\href{https://www.bdim.eu/item?id=BUMI_1926_1_5_5_216_0}{Biblioteca Digitale Italiana di Matematica}.

\end{thebibliography}
}


{\small
\begin{thebibliography}{1}
\bibitem{SUPBKN24}
C.~Borger, A.~Kretschmer, and B.~Nill,
\emph{Thin polytopes: lattice polytopes with vanishing local $h^*$-polynomial},
Int.\ Math.\ Res.\ Not.\ IMRN \textbf{2024} (2024), no.~7, 5619--5657.
\href{https://arxiv.org/abs/2207.09323v2}{arXiv:2207.09323v2}.
\end{thebibliography}
}
\end{document}